\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amssymb,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={Harmonic observation quotients and stable recovery from translated class portraits},pdfsubject={DOI: 10.5281/zenodo.23406562},pdfkeywords={finite groups; harmonic analysis; translated class portraits; stable recovery}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}

\newcommand{\1}{\mathbf 1}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\cl}{\mathrm{cl}}
\newcommand{\obs}{\mathrm{obs}}

\begin{document}
\title[Translated class portraits]{Harmonic observation quotients and stable recovery from translated class portraits}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{DOI: \href{https://doi.org/10.5281/zenodo.23406562}{10.5281/zenodo.23406562}.}
\date{16 October 2026}

\begin{abstract}
A scalar character does not observe a law on a non-Abelian group; it observes its conjugacy-class quotient.  We ask how translated copies of that quotient can recover the original law.  For a finite group and a set of left shifts $A$, the complete translated class portraits are faithful exactly when, for every irreducible representation $\pi$, the matrices $\{\pi(a):a\in A\}$ span $\End(V_\pi)$.  This turns recovery into a finite matrix-spanning problem and gives the lower bound $|A|\ge \max_\pi(\dim V_\pi)^2$.

For the dihedral group $D_{2m}$, $m\ge3$, the four shifts $1,r,s,rs$ attain that lower bound.  They recover every law and are minimal.  In a natural class-weighted norm we compute the exact smallest Gram eigenvalue (the squared singular value): with $L=m/\gcd(m,2)$, the raw four-portrait Gram minimum is $1-\cos(\pi/L)$, while the design-normalized value is half of it.  Thus exact minimal recovery becomes linearly ill-conditioned in $m$.  Balanced random families of $O(\log m)$ complete portraits have dimension-free conditioning, and a simultaneous-approximation argument proves that $\Theta(\log m)$ portraits are the matching order for stable nonadaptive equally weighted designs, by reduction to classical approximation bounds.  Throughout, a portrait is a full conjugacy-class law, not one scalar query or one empirical sample.
All minimal four-portrait dihedral designs are classified and have the same conditioning, so improving that conditioning requires more than four portraits.

For generalized dihedral groups over odd-order finite Abelian groups, we further characterize minimum-cardinality translated class portraits by affine generation, compute their full Gram spectrum, and identify a sharp worst-case stability bound for minimal designs, and the optimal asymptotic stability order $p^{-3}$ for the non-homocyclic family $C_p\oplus C_{p^2}$. Along primes $p\equiv1\pmod3$, the normalized leading coefficient is $2\pi^2/3$. We also give an eight-portrait recovery scheme with two unknown spectral nodes on $\operatorname{Dih}(\mathbb F_3^2)$, without asserting global heterogeneous-design optimality or an extension to other odd primes.
\end{abstract}
\maketitle

\section{The question: what does a harmonic observation see?}\label{sec:intro}
Let $P$ be the joint law of random variables $X_1,\ldots,X_d$ on topological groups $G_1,\ldots,G_d$, and let
\[
 Q=P_1\otimes\cdots\otimes P_d,\qquad \mu=P-Q.
\]
Independence is the statement $\mu=0$.  A harmonic dependence functional does not observe $\mu$ directly: it sees a family of Fourier coefficients.  Before assigning a norm or studying a sharp constant, one must identify the quotient of measures determined by that family.

For locally compact Abelian groups write $\widehat G_j$ for the Pontryagin dual and set
\[
 R_P(\gamma_1,\ldots,\gamma_d)
 =\int \prod_j\gamma_j(x_j)\,d\mu(x).
\]
For compact groups let $\pi_j$ range over irreducible finite-dimensional unitary representations and define
\[
 R_P(\boldsymbol\pi)
 =\E\bigotimes_j\pi_j(X_j)-\bigotimes_j\E\pi_j(X_j).
\]
We call
$D_{\mathrm{Ab}}(P)=\sup_{\boldsymbol\gamma}|R_P(\boldsymbol\gamma)|$
the \emph{full Abelian Fourier defect} and
$D_{\mathrm{mat}}(P)=\sup_{\boldsymbol\pi}\|R_P(\boldsymbol\pi)\|_{\mathrm{op}}$
the \emph{full compact matrix Fourier defect} (each in its stated group
setting). A \emph{harmonic factorization constant} is the supremum of
one such defect over a specified class of joint probability laws.
The full transforms are faithful. Replacing a matrix block by its trace,
however, changes the observation rather than merely weakening its norm.

\paragraph{Novelty boundary.}
The matrix-spanning criterion used below is the direct trace-pairing form of finite Fourier inversion and is not claimed as a new general representation-theoretic theorem. The specific contributions are the all-dihedral exact and minimal four-portrait design and its exact conditioning; the logarithmic order for stable nonadaptive equally weighted designs is established here by reduction to classical approximation and small-bias mechanisms, without a separate priority claim.  In Section~\ref{sec:cfv7_generalized_dih} the representation-theoretic lemma is standard; the specialized conclusions are the generalized-dihedral portrait criterion, its exact conditioning, and the $p^{-3}$ stability application. The planar lattice estimate and root-of-unity expansions are classical; their use here does not assert a new universal lattice theorem.

\section{Full observations and the conjugacy quotient}\label{sec:quotient}

\begin{theorem}[Full harmonic observations are faithful]\label{thm:faithful}
For second-countable locally compact Abelian block groups,
\[
 R_P(\boldsymbol\gamma)=0\ \text{for every }\boldsymbol\gamma
 \quad\Longleftrightarrow\quad P=Q.
\]
For second-countable compact block groups,
\[
 R_P(\boldsymbol\pi)=0\ \text{for every }\boldsymbol\pi
 \quad\Longleftrightarrow\quad P=Q.
\]
For two compact blocks,
\[
 \sup_{\pi,\rho}\|R_P(\pi,\rho)\|_{\rm op}\le1.
\]
\end{theorem}
\begin{proof}
In the Abelian case equality of the full Fourier--Stieltjes transforms of $P$ and $Q$ gives equality of the measures.  In the compact case, tensor products of matrix coefficients are uniformly dense in the continuous functions on the product group by Peter--Weyl~\cite{Folland}, so equality of all matrix blocks again gives $P=Q$.

For two blocks write $U=\pi(X)$ and $V=\rho(Y)$.  The residual is the expectation of the product of the centered operators.  Operator Cauchy--Schwarz yields
\[
 \|R_P(\pi,\rho)\|_{\rm op}^2
 \le
 \|I-(\E U)(\E U)^*\|_{\rm op}
 \|I-(\E V)^*(\E V)\|_{\rm op}
 \le1.
\]
\end{proof}

For a compact group $G$, let $\mathcal C(G)=G/\!/G$ be the conjugacy-class quotient and $c:G\to\mathcal C(G)$ the quotient map.  Write $\chi_\pi=\operatorname{tr}\pi$ and $d_\pi=\dim\pi$.

\begin{theorem}[Scalar characters see exactly the conjugacy quotient]\label{thm:conjugacy}
For second-countable compact groups $G_1,\ldots,G_d$, the residuals
\[
 \E\prod_j\frac{\chi_{\pi_j}(X_j)}{d_{\pi_j}}
 -\prod_j\E\frac{\chi_{\pi_j}(X_j)}{d_{\pi_j}}
\]
vanish for every tuple of irreducible representations if and only if
\[
 c_1(X_1),\ldots,c_d(X_d)
\]
are mutually independent.  Thus scalar irreducible characters are faithful precisely on the coordinatewise conjugacy quotient.
\end{theorem}
\begin{proof}
Finite linear combinations of irreducible characters are uniformly dense
in the continuous class functions by the central Peter--Weyl theorem~\cite{Folland,Serre,Diaconis}
(and form an exact linear basis only for finite groups).  Continuous class functions are precisely the pullbacks of continuous functions on $\mathcal C(G)$.  The linear span of products of irreducible characters is therefore dense in the continuous functions on $\prod_j\mathcal C(G_j)$.  Vanishing of all residuals is equivalent to equality between the joint pushforward on that quotient and the product of its marginals.
\end{proof}

\begin{proposition}[Functorial properties]\label{prop:functorial}
The full Abelian and full matrix defects are invariant under block permutations, independent group translations and coordinatewise topological automorphisms.  Coordinatewise continuous homomorphisms and marginalization cannot increase them.  Adjoining an independent coordinate preserves them exactly.
\end{proposition}
\begin{proof}
Translations multiply Fourier blocks by unitary matrices, and automorphisms reindex the dual or the irreducible representations.  If $f:G\to H$ is a continuous homomorphism and $\rho$ is an irreducible representation of $H$, then $\rho\circ f$ is a finite-dimensional unitary representation of $G$ and decomposes as a direct sum of irreducibles.  The corresponding residual is block diagonal after this decomposition, so its operator norm is bounded by the full defect on $G$.  Marginalization is obtained by choosing trivial representations on deleted coordinates.  If a new coordinate is independent, every new residual is the old residual tensored with the mean of a unitary representation, hence cannot be larger; the trivial representation gives equality.
\end{proof}

\begin{proposition}[Finite-group Plancherel normalization]\label{prop:plancherel}
For a complex signed measure $\nu$ on a finite group $G$,
\[
 \boxed{
 \sum_{x\in G}|\nu(x)|^2
 =\frac1{|G|}\sum_{\pi\in\widehat G}
 d_\pi\,\|\widehat\nu(\pi)\|_{\rm HS}^2.}
\]
The dimension factors $d_\pi$ are therefore structural.  Omitting them changes the observation norm.
\end{proposition}
\begin{proof}
This is the matrix-coefficient orthogonality relation applied to Fourier inversion.  Equivalently, the normalized matrix coefficients
$\sqrt{d_\pi/|G|}\,\pi_{ij}$ form an orthonormal basis of $\ell^2(G)$.
\end{proof}

\begin{proposition}[$S_3$ separation]\label{prop:s3}
Let $X=Y$ be uniform on the three transpositions of $S_3$.  Scalar-character observations give zero dependence, whereas the full matrix defect equals one.
\end{proposition}
\begin{proof}
All transpositions form one conjugacy class, so Theorem~\ref{thm:conjugacy} gives zero scalar-character defect.  In the standard real two-dimensional representation, the average of the three reflections is zero, while every $R\otimes R$ fixes $\operatorname{vec}(I)$.  The matrix residual therefore has operator norm at least one, and Theorem~\ref{thm:faithful} gives the reverse bound.
\end{proof}

The observation alphabet also changes sharp constants even in the Abelian case.

\begin{corollary}[Elementary binary groups]\label{cor:binary}
For $d\ge2$, the sharp universal harmonic factorization constant on nontrivial elementary Abelian $2$-groups is
\[
 \boxed{1+\left(1-\frac2d\right)^d.}
\]
\end{corollary}
\begin{proof}
All irreducible characters take values in $\{\pm1\}$.  The upper bound is the exact real-interval theorem in the companion profile paper~\cite[Proposition~8.1]{MartinevskiProfile}.  Choose one nontrivial character in each block and lift the extremal sign law through two points with character values $\pm1$ to attain the same value.
\end{proof}

The rest of the article asks how much of the lost matrix information can be restored by translating the scalar class observation.

\section{Translated class portraits on finite groups}\label{sec:portraits}
Let $G$ be finite.  For a signed measure $\nu$ on $G$ and $a\in G$, define its translated class portrait by
\[
 \mathcal P_a\nu=c_\#(L_a\nu),
 \qquad (L_a\nu)(x)=\nu(a^{-1}x).
\]
Thus $\mathcal P_a\nu(C)$ is the total mass of those $x$ for which $ax$ lies in the conjugacy class $C$.

\begin{lemma}[Portrait data and character data]\label{lem:portrait-data}
For every irreducible representation $\pi$ and every $a\in G$,
\[
 \sum_C\chi_\pi(C)\,\mathcal P_a\nu(C)
 =\operatorname{tr}\!\left(\pi(a)\widehat\nu(\pi)\right),
 \qquad
 \widehat\nu(\pi)=\sum_{x\in G}\nu(x)\pi(x).
\]
Consequently, a complete portrait is equivalent to the values of all irreducible characters after that shift.

If
\[
 \|y\|_{\cl}^2=\sum_C\frac{|y(C)|^2}{|C|},
\]
then
\[
 \|\mathcal P_a\nu\|_{\cl}
 =\|E_{\cl}L_a\nu\|_{\ell^2(G)},
\]
where $E_{\cl}$ is orthogonal averaging over conjugacy classes.
\end{lemma}
\begin{proof}
The first identity follows from $\chi_\pi(ax)=\operatorname{tr}(\pi(a)\pi(x))$.  Irreducible characters form a basis of the class functions, so their expectations determine the class masses and conversely.  For the second identity, $E_{\cl}L_a\nu$ is constant on a class $C$ with value $\mathcal P_a\nu(C)/|C|$; summing its squared modulus over $C$ gives the stated norm.
\end{proof}

\begin{theorem}[Matrix-spanning criterion]\label{thm:spanning}
Let $A\subseteq G$ be nonempty.  The following are equivalent.
\begin{enumerate}
\item The family $(\mathcal P_a\nu)_{a\in A}$ determines every complex signed measure $\nu$ on $G$.
\item It determines every real signed measure and every probability law.
\item For every irreducible representation $\pi$,
\[
 \boxed{\Span_{\C}\{\pi(a):a\in A\}=\End(V_\pi).}
\]
\end{enumerate}
If the criterion fails, there exist two distinct strictly positive probability laws with the same portraits.  In particular, every faithful shift set satisfies
\[
 \boxed{|A|\ge\max_{\pi\in\widehat G}(\dim V_\pi)^2.}
\]
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:portrait-data}, the data belonging to a fixed $\pi$ are the trace pairings
\[
 M\longmapsto\operatorname{tr}(\pi(a)M),\qquad a\in A,
\]
with $M=\widehat\nu(\pi)$.  The trace pairing on $\End(V_\pi)$ is nondegenerate, so these values determine $M$ exactly when the displayed span is the full matrix algebra.  Finite-group Fourier inversion then proves the equivalence of (1) and (3).

The portrait map has a real matrix.  Hence failure of injectivity after complexification gives a nonzero real signed measure $w$ in its kernel.  Every portrait records total mass, so $w(G)=0$.  For sufficiently small $t>0$, the laws
\[
 |G|^{-1}\1\pm tw
\]
are distinct and strictly positive, and their portraits coincide.  This proves (2) and the counterexample statement.  Finally, at least $(\dim V_\pi)^2$ matrices are needed to span $\End(V_\pi)$.
\end{proof}

\begin{corollary}[Independence from translated scalar portraits]\label{cor:portrait-independence}
Let $X_j$ take values in finite groups $G_j$, and let $A_j\subseteq G_j$ satisfy Theorem~\ref{thm:spanning}.  Then the variables are mutually independent if and only if, for every choice of irreducible representations and shifts,
\[
 \E\prod_j\chi_{\pi_j}(a_jX_j)
 =\prod_j\E\chi_{\pi_j}(a_jX_j),
 \qquad a_j\in A_j.
\]
\end{corollary}
\begin{proof}
For each coordinate, the shifted characters span all complex-valued functions by Theorem~\ref{thm:spanning} and finite Fourier inversion.  Their tensor products therefore span all functions on the product group.  Factorization on this spanning family is equivalent to equality of the joint law with the product of its marginals.
\end{proof}

\begin{remark}[Portraits are vectors]\label{rem:portrait-vector}
A complete portrait is a probability vector indexed by conjugacy classes, or equivalently the full vector of irreducible-character expectations.  It is not one scalar query.  Corollary~\ref{cor:portrait-independence} also requires mixed products across coordinates; separate marginal portraits cannot detect dependence.
\end{remark}

\section{Four portraits on every dihedral group}\label{sec:dihedral}
Let
\[
 D_{2m}=\langle r,s:r^m=s^2=1,\ srs=r^{-1}\rangle,
 \qquad m\ge3.
\]
Put $\zeta=e^{2\pi i/m}$.  Every multidimensional irreducible representation has dimension two and, in a suitable basis, has the form
\[
 R_k=\pi_k(r)=
 \begin{pmatrix}\zeta^k&0\\0&\zeta^{-k}\end{pmatrix},
 \qquad
 S=\pi_k(s)=
 \begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
where $\zeta^{2k}\ne1$.

\begin{theorem}[Exact recovery and minimality]\label{thm:dihedral-exact}
For every $m\ge3$, the four portraits
\[
 \boxed{\mathcal P_1\mu,\quad\mathcal P_r\mu,\quad
        \mathcal P_s\mu,\quad\mathcal P_{rs}\mu}
\]
determine every signed measure and every probability law on $D_{2m}$.  No family of at most three fixed translated complete class portraits is faithful for all laws.
\end{theorem}
\begin{proof}
For a two-dimensional irreducible representation the four shift matrices are
\[
 I,\quad R_k,\quad S,\quad R_kS.
\]
If
\[
 aI+bR_k+cS+dR_kS=0,
\]
comparison of the two diagonal entries gives
$b(\zeta^k-\zeta^{-k})=0$, hence $b=a=0$.  The two off-diagonal entries then give $d=c=0$.  Thus the four matrices form a basis of $M_2(\C)$.  One-dimensional irreducible representations impose no additional requirement.  Theorem~\ref{thm:spanning} proves sufficiency.

Every $D_{2m}$ with $m\ge3$ has a two-dimensional irreducible representation, so Theorem~\ref{thm:spanning} also gives the lower bound $|A|\ge4$.  This proves minimality, including both odd and even $m$.
\end{proof}

\begin{remark}[Explicit atom reconstruction]\label{rem:recurrence}
Write a signed measure as $(u_j,v_j)_{j\in\mathbb Z/m\mathbb Z}$ on the rotations $r^j$ and reflections $r^js$.  Equality of the portraits at $1$ and $r$ gives
\[
 u_j+u_{-j}=0,
 \qquad
 u_j+u_{-j-2}=0,
\]
so $u_{j+2}=u_j$.  For odd $m$ this is a constant killed by antisymmetry; for even $m$ it is constant on each parity class, and antisymmetry kills both constants.  The shifts $s,rs$ give the same recurrence for $v$.  This is a concrete inversion algorithm, while Theorem~\ref{thm:spanning} explains why four is the universal minimum.
\end{remark}

\section{Exact conditioning of the minimal design}\label{sec:conditioning}
For a multiset $A$ of $N$ shifts define the normalized observation norm
\[
 \|\mathcal T_A\nu\|_{\obs}^2
 =\frac2N\sum_{a\in A}\|\mathcal P_a\nu\|_{\cl}^2.
\]
The factor $2/N$ is chosen so that balanced redundant designs have a dimension-free limiting scale.  For four portraits it is one half of the raw sum of squared portrait norms.

Put
\[
 L=\frac{m}{\gcd(m,2)}.
\]

\begin{theorem}[Exact four-portrait squared singular value]\label{thm:four-conditioning}
On the zero-mass subspace of signed measures on $D_{2m}$, the smallest eigenvalue of the normalized Gram operator for $A_0=\{1,r,s,rs\}$ is
\[
 \boxed{\lambda_4(m)=\frac12\left(1-\cos\frac{\pi}{L}\right).}
\]
Equivalently, for the raw unnormalized sum of four squared portrait norms the smallest eigenvalue is
\[
 1-\cos\frac{\pi}{L}.
\]
Consequently,
\[
 \|\nu\|_{\ell^2(D_{2m})}
 \le\lambda_4(m)^{-1/2}
 \|\mathcal T_{A_0}\nu\|_{\obs},
 \qquad \nu(D_{2m})=0,
\]
and the constant is sharp even for differences of probability laws.
\end{theorem}
\begin{proof}
Split a signed measure into its rotation and reflection vectors, each identified with $\ell^2(\mathbb Z/m\mathbb Z)$.  Let
\[
 (E_hf)(j)=\frac12\bigl(f(j)+f(2h-j)\bigr).
\]
After a harmless reindexing, the raw four-portrait Gram operator on each coset is
\[
 E_0+E_1+2P,
\]
where $P$ is the projection onto constants if $m$ is odd and onto the two parity-constant vectors if $m$ is even.  The two terms $P$ arise from the portraits that move the chosen coset into the reflection coset.

On the Fourier pair spanned by
\[
 e_k(j)=m^{-1/2}e^{2\pi ikj/m},\qquad e_{-k},
\]
away from the fixed modes, $P=0$ and $E_0+E_1$ has eigenvalues
\[
 1\pm\left|\cos\frac{2\pi k}{m}\right|.
\]
The fixed modes have raw eigenvalue four and are not the bottleneck.  If $m$ is odd, the largest modulus of the displayed cosine on a nonfixed pair is $\cos(\pi/m)$; if $m$ is even, it is $\cos(2\pi/m)$.  Both cases equal $\cos(\pi/L)$.  Multiplication by the normalization factor $2/4$ gives the stated $\lambda_4(m)$.

A real eigenvector for the least eigenvalue has zero total mass.  Adding and subtracting a sufficiently small multiple of it from the uniform law gives two probability laws for which equality holds in the inverse estimate.
\end{proof}

Thus four portraits are information-theoretically minimal but not uniformly well conditioned:
\[
 \lambda_4(m)\asymp L^{-2},
 \qquad
 \lambda_4(m)^{-1/2}\asymp L.
\]
The next section asks how much redundancy removes this deterioration.

\section{Stable redundant portrait designs}\label{sec:redundant}
Consider a multiset of shifts containing $K_0$ rotations $r^{h_{0,j}}$ and $K_1$ reflections $r^{h_{1,j}}s$, with $N=K_0+K_1$.  Indices may be reduced modulo $L$.

\begin{lemma}[Fourier blocks of an arbitrary design]\label{lem:design-blocks}
Index the nontrivial Fourier pairs by their effective character
$k$ on $\mathbb Z/L\mathbb Z$. For even $m$, this is the original
Fourier frequency modulo $L$; for odd $m$ it is the doubled frequency
$k\equiv2k_{\mathrm{phys}}\pmod m$. On each such pair of coset
$i\in\{0,1\}$, the two normalized Gram eigenvalues are
\[
 \boxed{
 \lambda_{i,k}^{\pm}
 =\frac{K_i}{N}
 \left(
 1\pm
 \left|\frac1{K_i}\sum_{j=1}^{K_i}
 e^{2\pi i k h_{i,j}/L}\right|
 \right).}
\]
If $K_i\le1$, the design has a zero nontrivial eigenvalue.  Constant and, when present, parity modes are not the smallest modes.
\end{lemma}
\begin{proof}
On a Fourier pair, each class-averaging projection is $(I+R_h)/2$, where $R_h$ interchanges the two frequencies with the geometric phase
$e^{4\pi i k_{\mathrm{phys}}h/m}$; after the effective relabelling
above this is $e^{2\pi ikh/L}$.  Summing the rank-one orthogonal projections and multiplying by $2/N$ gives a Hermitian $2\times2$ matrix with diagonal $K_i/N$ and off-diagonal modulus
\[
 \frac1N\left|\sum_j e^{2\pi ikh_{i,j}/L}\right|.
\]
Its eigenvalues are the displayed quantities.  For $K_i=1$ the smaller one vanishes.  The fixed modes receive the additional class-total projections and cannot be the bottleneck.
\end{proof}

\begin{theorem}[Rigidity of minimal four-portrait designs]\label{thm:four-rigidity}
Let $m\ge3$ and $L=m/\gcd(m,2)$.  A set of four shifts
$A\subset D_{2m}$ determines every law through its complete translated
class portraits if and only if it consists of two rotations
$r^h,r^{h'}$ and two reflections $r^gs,r^{g'}s$ such that
$h-h'$ and $g-g'$ are units modulo $L$.
Every such design has the same normalized least Gram eigenvalue
\[
 \lambda_{\min}(A)=\frac{1-\cos(\pi/L)}2.
\]
The number of unordered four-element designs is
$[m\varphi(L)/2]^2$ if $m$ is odd and $[m\varphi(L)]^2$ if $m$
is even.
\end{theorem}
\paragraph{What rigidity adds.}
Four portraits are the information-theoretic minimum, but perhaps a
different selection of four shifts would repair their poor conditioning.
The Fourier-block formula rules this out: injectivity forces two shifts
from each reflection coset, and each pair must have a unit difference.
Such differences merely permute the dangerous Fourier modes, leaving
the smallest eigenvalue unchanged.  Improving conditioning therefore
requires more than four portraits.
\begin{proof}
With four shifts, Lemma~\ref{lem:design-blocks} implies that both
coset counts are at least two, so $K_0=K_1=2$.  Write the within-coset
differences as $d_0=h-h'$ and $d_1=g-g'$.  For a nontrivial effective
frequency $k$ the two eigenvalues from coset $i$ are
$\tfrac12(1\pm|\cos(\pi kd_i/L)|)$.  The smallest is positive
for all relevant $k$ exactly when each $d_i$ is a unit modulo $L$.
If $d_i$ is a unit, its multiplication permutes the nonzero frequencies;
the maximal value of $|\cos(\pi kd_i/L)|$ on the nonfixed Fourier
pairs is $\cos(\pi/L)$.  Thus the least normalized eigenvalue is
$(1-\cos(\pi/L))/2$, independently of the chosen shifts.
For odd $m$ the number of unordered rotation pairs with a unit
difference is $m\varphi(L)/2$.  For even $m$, every residue difference
modulo $L$ has two lifts modulo $m$, giving $m\varphi(L)$ rotation
pairs.  The same count holds for reflection pairs, and the two choices
are independent.
\end{proof}

\begin{theorem}[Random balanced designs]\label{thm:random-design}
Choose $h_1,\ldots,h_K$ independently and uniformly in $\mathbb Z/m\mathbb Z$, and measure the $2K$ portraits shifted by
\[
 r^{h_j},\qquad r^{h_j}s.
\]
Let $0<\varepsilon<1$ and $0<\eta<1$.  If
\[
 \boxed{
 K\ge\frac4{\varepsilon^2}\log\frac{4m}{\eta},}
\]
then, with probability at least $1-\eta$ over the design,
\[
 \boxed{\lambda_{\min}\ge\frac{1-\varepsilon}{2}.}
\]
Hence the inverse $\ell^2$ amplification is at most
\[
 \sqrt{\frac2{1-\varepsilon}},
\]
independently of $m$ in the normalized observation norm.
\end{theorem}
\begin{proof}
For each nontrivial frequency the relevant average is
\[
 K^{-1}\sum_{j=1}^K e^{2\pi ikh_j/L},
\]
whose expectation is zero.  Applying Hoeffding to its real and imaginary parts gives
\[
 \Pr\left(
 \left|K^{-1}\sum_j e^{2\pi ikh_j/L}\right|>\varepsilon
 \right)
 \le4e^{-K\varepsilon^2/4}.
\]
There are fewer than $m$ relevant Fourier pairs across both cosets.  The union bound and Lemma~\ref{lem:design-blocks} give the claim.
\end{proof}

The probability in Theorem~\ref{thm:random-design} concerns the random choice of shifts.  It is not a confidence level for estimating the portraits from samples.

\begin{theorem}[Necessary logarithmic redundancy]\label{thm:lower-design}
Let $A$ be an arbitrary fixed, nonadaptive, equally weighted multiset of $N$ complete portraits.  Put
\[
 K=\min(K_0,K_1).
\]
If $K\le1$, then $\lambda_{\min}=0$.  If $K\ge2$ and an integer $Q\ge3$ satisfies
\[
 Q^{K-1}<L,
\]
then
\[
 \boxed{\lambda_{\min}\le\sin^2\frac{\pi}{Q}.}
\]
For $0<\gamma<1/2$, define
\[
 Q_\gamma=
 \left\lfloor
 \frac{\pi}{\arcsin\sqrt\gamma}
 \right\rfloor+1.
\]
Every design with $\lambda_{\min}\ge\gamma$ must satisfy
\[
 \boxed{
 N\ge
 2+\frac{2\log L}{\log Q_\gamma}.}
\]
The lower bound is witnessed by actual pairs of probability laws.
\end{theorem}
\begin{proof}
The case $K\le1$ follows from Lemma~\ref{lem:design-blocks}.  Choose the smaller coset, subtract its first shift from all the others, and consider the $L$ points
\[
 \left(
 \frac{k(h_2-h_1)}L,\ldots,
 \frac{k(h_K-h_1)}L
 \right)\pmod1,
 \qquad k=0,\ldots,L-1.
\]
If $Q^{K-1}<L$, two points lie in the same one of the $Q^{K-1}$ half-open boxes of the unit cube.  Their nonzero difference gives a frequency $k$ for which every relative phase has a representative of modulus less than $2\pi/Q$.

For $Q\ge5$, the real part of the character average is at least $\cos(2\pi/Q)>0$.  Lemma~\ref{lem:design-blocks} then gives
\[
 \lambda_{\min}
 \le\frac KN\left(1-\cos\frac{2\pi}{Q}\right)
 \le\sin^2\frac{\pi}{Q}.
\]
For $Q=3,4$, the same conclusion follows directly from
$\lambda_{\min}\le K/N\le1/2$.

Since $0<\gamma<1/2$, one has $Q_\gamma\ge5$ and
\[
 \sin^2(\pi/Q_\gamma)<\gamma.
\]
Therefore $\lambda_{\min}\ge\gamma$ forces
$Q_\gamma^{K-1}\ge L$, hence
\[
 K\ge1+\frac{\log L}{\log Q_\gamma}.
\]
Finally $N\ge2K$.

A real unit vector $w$ in the weak Fourier mode has zero total mass.  For sufficiently small $t>0$, the laws
\[
 u\pm tw,
 \qquad u(g)=|D_{2m}|^{-1},
\]
are nonnegative, and their observation-to-signal norm ratio is exactly the square root of the corresponding Gram eigenvalue.  Thus the lower bound applies to probability recovery, not only to abstract signed vectors.
\end{proof}

\begin{corollary}[Sharp logarithmic order]\label{cor:log-order}
Fix $0<\gamma<1/2$.  Among fixed nonadaptive equally weighted complete translated-class designs on $D_{2m}$,
\[
 \boxed{N_{\min}(m,\gamma)=\Theta_\gamma(\log m)}
 \qquad(m\to\infty).
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:lower-design} gives the lower bound.  In Theorem~\ref{thm:random-design}, choose
\[
 \varepsilon=1-2\gamma
\]
and a fixed $\eta<1$.  A design with $N=2K=O_\gamma(\log m)$ and $\lambda_{\min}\ge\gamma$ then exists with positive probability.
\end{proof}

The order $\Theta(\log m)$ follows the classical small-bias/expander
phenomenon (cf.~Alon--Roichman~\cite{AlonRoichman1994} and small-bias designs~\cite{NaorNaor}); but the observation here is a complete conjugacy-class portrait and the norm is the exact dihedral inverse Gram norm.  We do not claim optimal constants, an adaptive lower bound or a statistical sample-complexity theorem.

\section{Generalized dihedral portraits and minimal stable designs}\label{sec:cfv7_generalized_dih}

The preceding four-portrait theorem concerns cyclic rotation groups.  We now
consider the larger family $G=\operatorname{Dih}(H)=H\rtimes\{1,s\}$,
where $H$ is a \emph{nontrivial} finite Abelian group of odd order and
$sxs^{-1}=-x$ for $x\in H$ (in additive notation).  Put
$r(H)=\min\{|E|:\langle E\rangle=H\}$ and $n=\exp(H)$.
A \emph{complete portrait} is still the class-mass vector of
Section~\ref{sec:portraits}, not a scalar character evaluation.
For $H=C_m$ with $m$ odd one recovers $D_{2m}$, and the statements below
reduce to the results of Sections~\ref{sec:dihedral}--\ref{sec:redundant}
(Remark~\ref{rem:cfv7_cyclic_check}).

\begin{lemma}[Character blocks and the local rank obstruction]\label{lem:cfv7_schur_local}
Write $D=\max_{\pi\in\widehat G}\dim\pi$, regard $\ell^2(G)$ as a complex
Hilbert space, and put $H_0=\{f\in\ell^2(G):\sum_{g\in G}f(g)=0\}$.  For
$a\in G$ let
\[
 T_a=L_a^{-1}E_{\cl}L_a\big|_{H_0},
\]
the orthogonal projector onto $H_0\cap L_a^{-1}(\text{class functions})$.
By Lemma~\ref{lem:portrait-data}, $\|\mathcal P_a\nu\|_{\cl}^2=\langle T_a\nu,\nu\rangle$.
Then
\[
 \max_{0\ne W\le H_0}
 \left\lceil\frac{\dim W}
 {\max_{a\in G}\operatorname{rank}(T_a|_W)}\right\rceil
 =D^2.
\]
The associated \emph{weighted operator-frame relaxation} has the
same value:
\[
 \inf\left\{\sum_{a\in G}w_a:
 w_a\ge0,\ \sum_{a\in G}w_a T_a\succeq I_{H_0}\right\}=D^2.
\]
This relaxation allows arbitrary nonnegative weights and is not an
unweighted cardinality formula.  Both are generally smaller than the
true number of required portraits.
\end{lemma}
\begin{proof}
Finite Fourier transformation decomposes $\ell^2(G)$ into the two-sided
matrix-coefficient blocks $B_\pi$, $\dim B_\pi=d_\pi^2$.  Every $T_a$
preserves every block and has rank one on it, because $E_{\cl}$ maps
$B_\pi$ onto the line spanned by a character.  The average
$|G|^{-1}\sum_aT_a$ commutes with left and with right translations
($E_{\cl}$ commutes with conjugation), so Schur's lemma for the
irreducible $G\times G$-module $B_\pi$ gives $|G|^{-1}\sum_aT_a=d_\pi^{-2}I$
on $B_\pi$; on $H_0$ the average is therefore $\succeq D^{-2}I$.  For an
orthogonal projector $\operatorname{rank}(T_a|_W)\ge\operatorname{tr}(P_WT_aP_W)$,
hence for every $W\le H_0$ of dimension $w$,
\[
 \max_a\operatorname{rank}(T_a|_W)\ \ge\
 \max_a\operatorname{tr}(P_WT_aP_W)\ \ge\ w/D^2.
\]
On a block $B_\pi$ with $d_\pi=D$ every $T_a$ has rank one, so the local
bound is attained.  (If $G$ is Abelian, then $D=1$ and every class
portrait already observes the full law.)

For the weighted-frame statement, the uniform choice $w_a=D^2/|G|$ gives
$\sum_aw_aT_a\succeq I_{H_0}$ with total weight $D^2$.  Conversely,
restricting a feasible family to a block with $d_\pi=D$ and taking traces
gives $\sum_aw_a=\sum_aw_a\operatorname{tr}(T_a|_{B_\pi})\ge D^2$.
These are direct specializations of finite Fourier inversion and Schur
orthogonality, equivalently of the bound $|X|\ge d^2$ for unitary
$1$-designs~\cite{RoyScott}; no novelty is claimed for this lemma.
\end{proof}

For each of the two cosets of $H$ choose centres $B_0,B_1\subset H$;
write $m_i=|B_i|$.  A rotation shift $b$ acts on the rotation coset
through the reflection $x\mapsto-2b-x$, and a reflection shift $bs$
acts on the reflection coset through $x\mapsto2b-x$.  Recording the
centre $-b$ in the first case, the portrait restricted to its
informative coset is the orthogonal reflection-average operator
\[
  (Q_bf)(x)=\tfrac12\bigl(f(x)+f(2b-x)\bigr),\qquad x\in H,\quad b\in B_i.
\]
A portrait centred in the other coset supplies only the total mass of
this coset, which is already available once any full portrait is taken.
For a character $\chi\in\widehat H$ set
$S_\chi(B)=\sum_{b\in B}\chi(2b)$.

\begin{theorem}[Exact generalized-dihedral portrait complexity]
\label{thm:cfv7_dih_affine}
Let $H$ be as above and let $B_0,B_1$ be the centres of the two shift
types.  Their complete portraits determine every signed measure on
$\operatorname{Dih}(H)$ if and only if
\[
 \langle B_0-B_0\rangle=H=\langle B_1-B_1\rangle.
\]
Consequently, over all choices of shifts, the smallest possible number
of complete portraits is
\[
 \boxed{N_{\min}=2\bigl(r(H)+1\bigr).}
\]
The criterion and lower bound continue to hold when uniqueness is
required only for strictly positive probability measures.
\end{theorem}
\begin{proof}
The conjugacy classes of $G$ consist of $\{0\}$, pairs $\{x,-x\}$
inside $H$, and the full reflection coset $Hs$ (conjugation by $y$ sends
$xs$ to $(x+2y)s$, and $2$ is invertible on $H$).  Thus shifts of the two
coset types interrogate the two unknown coset components separately,
through the operators $Q_b$.

For $\chi\ne1$ the span of $\chi,\chi^{-1}$ is a two-dimensional
Fourier block (odd order ensures $\chi\ne\chi^{-1}$).  In this block
$Q_b$ is the rank-one projection onto a line whose normal direction
is determined by $\chi(2b)$.  Two such lines span the block exactly
when their character phases differ.  Therefore $\{Q_b:b\in B_i\}$
is injective on its entire coset precisely when for every $\chi\ne1$
there are $b,b'\in B_i$ with $\chi(2(b-b'))\ne1$.
Multiplication by $2$ is an automorphism of $H$, so the latter property
is equivalent by character separation to $\langle B_i-B_i\rangle=H$.
The constant Fourier components are observed as coset masses.

A set with $m_i$ centres has at most $m_i-1$ difference-generators,
so $m_i\ge r(H)+1$.  Conversely, if $e_1,\ldots,e_r$ generate $H$,
then $B_i=\{0,e_1,\ldots,e_r\}$ meets the criterion.  A nonzero
null vector has total mass zero, and sufficiently small perturbations
of the uniform probability law give distinct strictly positive laws
with identical portraits.  Thus positivity cannot lower the minimum.
\end{proof}

\begin{remark}[Compatibility gap and generation count]\label{rem:cfv7_gap}
Here $D=2$, so Lemma~\ref{lem:cfv7_schur_local} and
Theorem~\ref{thm:spanning} give only $N\ge4$.  The \emph{compatibility
gap} $N_{\min}-D^2=2(r(H)-1)$ vanishes exactly for cyclic $H$.  The
condition $\langle B-B\rangle=H$ says that $B$ generates the Takasaki
quandle $x\triangleright y=2x-y$ of $H$, and the count $r(H)+1$ is the
odd-order case of Bergman's generator formula for core quandles of
Abelian groups~\cite[Thm.~8.1]{BergmanCore}.  For even order the
reflections split into $[H:2H]$ classes and the criterion changes.
\end{remark}

\begin{theorem}[Exact class-weighted Gram spectrum]
\label{thm:cfv7_dih_frame}
Equip each complete portrait with the class-weighted norm in
Lemma~\ref{lem:portrait-data}, and let $\mathcal T$ stack the portraits
\emph{without averaging over shifts}.  The nonconstant Fourier blocks
associated to $\chi\ne1$ have Gram eigenvalues
\[
 \boxed{\frac{m_i+|S_\chi(B_i)|}{2},\quad
        \frac{m_i-|S_\chi(B_i)|}{2}},\qquad i=0,1.
\]
The constant and sign components have eigenvalue $m_0+m_1$.  If both
families affinely generate $H$, put
\[
 \gamma_* = \min_{i=0,1}\min_{\chi\ne1}
      \frac{m_i-|S_\chi(B_i)|}{2}>0.
\]
Then the inverse operator has exact norm $\gamma_*^{-1/2}$ on the
zero-mass subspace and the squared Euclidean condition number for the
full observation operator is exactly
\[
 \boxed{\kappa_2^2=(m_0+m_1)/\gamma_*.}
\]
These equalities refer to this natural class-weighted norm; they do
not assert the same constants for arbitrary noise norms.
\end{theorem}
\begin{proof}
On the rotation coset the Gram operator is
$\sum_{b\in B_0}Q_b+m_1P_{\mathrm{const}}$, and on the reflection coset
$\sum_{b\in B_1}Q_b+m_0P_{\mathrm{const}}$; the projections onto
constants come from the portraits centred in the other coset.  On a
pair $\chi,\bar\chi$ the $Q_b$ are rank-one orthogonal projections with
double-angle phase $\chi(2b)$, and their sum is
$\frac12\bigl(\begin{smallmatrix}m_i&\overline{S_\chi}\\S_\chi&m_i\end{smallmatrix}\bigr)$,
with the stated eigenvalues.  The trivial and sign representations are
observed by every complete portrait.  Character blocks are mutually
orthogonal in the class-weighted norm, and $(m_i+|S_\chi|)/2\le m_i$, so
the least Gram eigenvalue on the zero-mass subspace is $\gamma_*$ and the
largest is $m_0+m_1$.  Theorem~\ref{thm:cfv7_dih_affine} gives
$\gamma_*>0$.
\end{proof}

\begin{remark}[Consistency with the cyclic case]\label{rem:cfv7_cyclic_check}
For $H=C_m$, $m$ odd, and $B_0=B_1=\{0,1\}$ one has
$|S_\chi|=2|\cos(2\pi k/m)|$, so Theorem~\ref{thm:cfv7_dih_frame} gives
the raw eigenvalues $1\pm|\cos(2\pi k/m)|$ of
Theorem~\ref{thm:four-conditioning}; multiplying by the factor $2/N$ of
Section~\ref{sec:conditioning} gives Lemma~\ref{lem:design-blocks}.
Likewise $\Gamma_{m,1}=1-\cos(\pi/m)$ below is the raw minimum of
Theorem~\ref{thm:four-conditioning}, and the homocyclic rigidity below
is Theorem~\ref{thm:four-rigidity} for odd $m$.
\end{remark}

\begin{theorem}[A natural sharp guarantee for minimal designs]
\label{thm:cfv7_dih_gamma}
For $r=r(H)$, $m=r+1$ and the odd exponent $n=\exp(H)$ define
\[
 \Gamma_{n,r}=\frac{m-\sqrt{m^2-2(m-1)(1-\cos(2\pi/n))}}{2}.
\]
Every injective design with the minimum $2m$ portraits satisfies
$\gamma_*\ge\Gamma_{n,r}$ and
\[
 \kappa_2\le\sqrt{\frac{2m}{\Gamma_{n,r}}}.
\]
The bound is attained by the affine basis
$\{0,e_1,\ldots,e_r\}$ in both cosets, for generators from an
invariant-factor decomposition of $H$.  If $H=(C_n)^r$, every
cardinality-minimal injective design has precisely the same condition
number: the displayed bound is the optimum \emph{within that class of
designs}, not among redundant designs.
\end{theorem}
\begin{proof}
If $u_1,\ldots,u_m$ are $n$-th roots of unity not all identical,
\[
 \Bigl|\sum_j u_j\Bigr|^2
 =m^2-2\sum_{j<\ell}(1-\cos(\arg(u_j/u_\ell))).
\]
If the values split into groups of sizes $n_1,\ldots,n_t$, $t\ge2$, the
number of differing pairs is $\sum_{a<b}n_an_b\ge n_1(m-n_1)\ge m-1$, and
each nonzero angular difference contributes at least $1-\cos(2\pi/n)$.
This gives the upper bound $m^2-2(m-1)(1-\cos(2\pi/n))$ for the modulus
squared, hence the $\Gamma_{n,r}$ estimate.  Equality is attained when
all but one character phase equal $1$ and the last is a neighbouring
$n$-th root, which is achieved by a character supported on the
maximal-order factor of an affine generating basis; multiplication by
$2$ is invertible modulo odd $n$.

For $H=(C_n)^r$, the $r$ difference vectors of a cardinality-minimal
affine generating set generate the free $\mathbb Z/n\mathbb Z$-module
$H$ and hence form a basis (a surjective endomorphism of a finitely
generated module is bijective).  So the set differs from
$\{0,e_1,\ldots,e_r\}$ by a translation and an automorphism.  These
changes preserve the multiset of $|S_\chi|$ as $\chi$ ranges over
nontrivial characters.  Thus all minimal designs attain the same least
Gram eigenvalue.
\end{proof}

\begin{proposition}[Strict improvement without added portraits]
\label{prop:cfv7_dih_shear}
For odd prime $p$, take $H=C_p\oplus C_{p^2}$, with standard
generators $e_1,e_2$, and use in both cosets either
\[
 B_{\mathrm{can}}=\{0,e_1,e_2\},\qquad
 B_{\mathrm{sh}}=\{0,e_1+e_2,e_1+2e_2\}.
\]
Both designs consist of six portraits and are injective.  With
$\theta=2\pi/p^2$, their exact least Gram eigenvalues are
\[
 \gamma_{\mathrm{can}}=\frac{3-\sqrt{5+4\cos\theta}}2,
 \qquad\gamma_{\mathrm{sh}}=1-\cos\theta
 >\gamma_{\mathrm{can}}.
\]
Consequently $\kappa_{\mathrm{sh}}<\kappa_{\mathrm{can}}$ and
$\kappa_{\mathrm{can}}/\kappa_{\mathrm{sh}}\to\sqrt3$
as $p\to\infty$.  This does not assert optimality among all six-portrait designs;
see Theorem~\ref{thm:cfv7_p12_optimal_order} for the asymptotically
optimal order.
\end{proposition}
\begin{proof}
Both difference sets generate $H$.  The first value follows from
Theorem~\ref{thm:cfv7_dih_gamma} with $n=p^2$, $r=2$.  For the second,
character values on the three centres take the form
$\{1,\zeta^a,\zeta^b\}$, $\zeta=e^{2\pi i/p^2}$, where
$a=pu+v$, $b=pu+2v$ modulo $p^2$, after absorbing the invertible
factor $2$.  If two phases coincide ($a\equiv b$ forces $v\equiv0$, while
$a\equiv0$ or $b\equiv0$ forces $pu\equiv-v$ or $pu\equiv-2v$), the
multiset is $\{1,1,\omega\}$ or
$\{1,\omega,\omega\}$ with $\omega$ a nontrivial $p$-th root of unity, and
the modulus is at most $\sqrt{5+4\cos(2\pi/p)}$.

If the three phases are distinct, let $\alpha,\beta\le\gamma$ be the arcs
between consecutive points, $\alpha+\beta+\gamma=2\pi$.  Then
$|S|^2=3+2(\cos\alpha+\cos\beta+\cos\gamma)$ and
$\partial_\alpha(\cos\alpha+\cos\beta+\cos(\alpha+\beta))
=-2\sin(\alpha+\beta/2)\cos(\beta/2)\le0$, since $\alpha+\beta/2\le\pi$ and
$\beta<\pi$; the same holds in $\beta$.  Hence $|S|\le1+2\cos\theta$,
with equality for three consecutive roots, which occurs for $u=0,v=1$.

It remains to show $\sqrt{5+4\cos(2\pi/p)}<1+2\cos\theta$.  With
$s=\sin(\pi/p)$ and $t=\sin(\pi/p^2)$ this is $9-8s^2<(3-4t^2)^2$, i.e.
$s^2>3t^2-2t^4$.  Since $3\pi/p^2\le\pi/p\le\pi/3$, the triple-angle
formula gives $s\ge3t-4t^3$, and
$(3t-4t^3)^2-(3t^2-2t^4)=2t^2(3-11t^2+8t^4)>0$ because
$t^2\le\sin^2(\pi/9)<3/8$.  This holds for every odd $p\ge3$.
Thus $\max_{\chi\ne1}|S_\chi(B_{\mathrm{sh}})|=1+2\cos\theta$;
substitution in Theorem~\ref{thm:cfv7_dih_frame} gives the result.
Taylor expansion, $\gamma_{\mathrm{sh}}\sim\theta^2/2$ and
$\gamma_{\mathrm{can}}\sim\theta^2/6$, yields the ratio $\sqrt3$.
\end{proof}

\begin{proposition}[A universal ceiling for minimal designs]
\label{prop:cfv7_dih_ceiling}
Let $\iota=n^r/|H|$ and $L=\lfloor\iota^{1/r}\rfloor$.  Every injective
design with the minimum $2(r+1)$ portraits satisfies
\[
 \gamma_*\ \le\ \frac{\pi^2\,r\,L^2}{n^2}.
\]
In particular, for $H=C_p\oplus C_{p^2}$ every six-portrait design has
$\gamma_*\le2\pi^2p^{-3}$, whereas
$\gamma_{\mathrm{can}},\gamma_{\mathrm{sh}}\asymp p^{-4}$.
\end{proposition}
\begin{proof}
Translate so that $B=\{0,x_1,\ldots,x_r\}$.  The elements $2x_i$ generate
$H$, so $\chi\mapsto(\chi(2x_1),\ldots,\chi(2x_r))$ embeds $\widehat H$
into $(\mu_n)^r\cong(\mathbb Z/n)^r$; the preimage $\Lambda\subset\mathbb Z^r$
of its image has index $\iota$; since $|H|\ge n$, one has
$\iota\le n^{r-1}$ and hence $L<n$.  The $(L+1)^r>\iota$ points of
$\{0,\ldots,L\}^r$ contain two in the same coset of $\Lambda$; their
difference $(a_1,\ldots,a_r)\ne0$ has $|a_i|\le L<n$ and therefore
corresponds to some $\chi\ne1$.  Using $1-\cos y\le y^2/2$,
\[
 m-|S_\chi(B)|\le\sum_i\Bigl(1-\cos\frac{2\pi a_i}{n}\Bigr)
 \le\frac{2\pi^2}{n^2}\sum_ia_i^2\le\frac{2\pi^2rL^2}{n^2}.
\]
Halving gives the claim.  For $C_p\oplus C_{p^2}$, $n=p^2$, $r=2$,
$\iota=p$ and $L\le\sqrt p$.
\end{proof}

\begin{theorem}[Optimal asymptotic order for six-portrait designs]
\label{thm:cfv7_p12_optimal_order}
Let $p$ be an odd prime and $H=C_p\oplus C_{p^2}$.  For an affine
three-centre generating set $B\subset H$ write
\[
 \gamma(B)=\min_{\chi\ne1}\frac{3-\bigl|\sum_{b\in B}\chi(2b)\bigr|}{2},
 \qquad M_p=\max_{|B|=3,\,\langle B-B\rangle=H}\gamma(B).
\]
If the two cosets of $\operatorname{Dih}(H)$ use the same $B$, the
smallest squared singular value of the six-portrait operator on its
zero-mass subspace, in the raw class-weighted norm of
Theorem~\ref{thm:cfv7_dih_frame}, is $\gamma(B)$.  Since an arbitrary
injective six-portrait design has $\gamma_*=\min\{\gamma(B_0),\gamma(B_1)\}$,
$M_p$ is also the optimum over all such designs.  For every odd prime,
\[
 \boxed{\frac{(1-p^{-1/2})^2}{3p^3}<M_p\le\frac{2\pi^2}{p^3}.}
\]
In particular $M_p=\Theta(p^{-3})$, whereas the canonical and shear
designs of Proposition~\ref{prop:cfv7_dih_shear} satisfy
\[
 \gamma_{\mathrm{can}}\sim\frac{2\pi^2}{3p^4},\qquad
 \gamma_{\mathrm{sh}}\sim\frac{2\pi^2}{p^4}.
\]
Moreover, along primes $p\equiv1\pmod3$,
\[
 \boxed{M_p=\left(\frac{2\pi^2}{3}+o(1)\right)p^{-3}.}
\]
A design achieving the last asymptotic value is
$B_t=\{0,e_2,e_1+t e_2\}$, where
$t^2-t+1\equiv0\pmod p$ and $(e_1,e_2)$ are standard generators.
The finite-$p$ maximizing design and sharp finite-$p$ constant are
not determined by this assertion.
\end{theorem}
\begin{proof}
Translate a generating triple to $\{0,x,y\}$ and put
$\zeta=\exp(2\pi i/p^2)$.  The map
\[
 \widehat H\longrightarrow(\mathbb Z/p^2\mathbb Z)^2,
 \qquad\chi\longmapsto(a,b),\quad
 \chi(2x)=\zeta^a,\quad\chi(2y)=\zeta^b
\]
is injective, with image a subgroup of index $p$.  Its full inverse
image $\Lambda\subset\mathbb Z^2$ is a lattice of index $p$.
Let $L=\lfloor\sqrt p\rfloor$.  Since $(L+1)^2>p$, two points of
$\{0,\ldots,L\}^2$ have the same image in $\mathbb Z^2/\Lambda$.
Their nonzero difference $(a,b)\in\Lambda$ has
$|a|,|b|\le L<p^2$ and therefore represents a nontrivial character.
Using $|1+\zeta^a+\zeta^b|\ge1+\cos(2\pi a/p^2)+\cos(2\pi b/p^2)$ and
$1-\cos u\le u^2/2$ yields
\[
 \gamma(B)\le\frac12\bigl[(1-\cos(2\pi a/p^2))+
 (1-\cos(2\pi b/p^2))\bigr]
 \le\frac{\pi^2(a^2+b^2)}{p^4}\le\frac{2\pi^2}{p^3}.
\]

For the lower bound consider $B_t=\{0,e_2,e_1+t e_2\}$ with
$t\in\mathbb F_p$.  Its character exponent lattice is
\[
 \Lambda_t=\{(a,b)\in\mathbb Z^2:b\equiv ta\pmod p\}.
\]
Set $L_0=\lfloor(\sqrt p-1)/2\rfloor$, so
$(2L_0+1)^2-1<p$.  For a nonzero integer pair
$0<\max(|a|,|b|)\le L_0$ the congruence
$b\equiv ta\pmod p$ either is impossible ($a=0$), or forbids exactly
one value of $t\in\mathbb F_p$ ($a\ne0$).  Hence there exists $t$
for which $\Lambda_t$ has no such nonzero short vector.
Choose centred representatives
$|a|,|b|\le(p^2-1)/2$ of each nontrivial character.  At least one
coordinate has absolute value at least $L_0+1$.  If
$S=1+\zeta^a+\zeta^b$, the exact identity
\[
 9-|S|^2=2\bigl[(1-\cos\alpha)+(1-\cos\beta)
 +(1-\cos(\alpha-\beta))\bigr],\quad
 \alpha=2\pi a/p^2,\quad\beta=2\pi b/p^2
\]
and $3+|S|\le6$ imply
\[
 \frac{3-|S|}{2}\ge\frac{1-\cos\alpha}{6}
 \ge\frac{4a^2}{3p^4}
\]
whenever $|a|\ge L_0+1$ (otherwise use $b$).  Here
$1-\cos u\ge2u^2/\pi^2$ on $[-\pi,\pi]$.
Therefore $\gamma(B_t)\ge4(L_0+1)^2/(3p^4)$, which is strictly
larger than $(\sqrt p-1)^2/(3p^4)$.
This proves the two-sided bound.  The canonical and shear asymptotics
follow directly by expanding the exact trigonometric formulas.

For the sharper subsequence, consider the positive quadratic form
$Q(a,b)=a^2-ab+b^2$.  Every index-$p$ lattice $\Lambda$ satisfies
\[
 \min_{v\in\Lambda\setminus\{0\}}Q(v)\le p.
\]
Indeed let $v$ be a shortest nonzero (and therefore primitive) lattice
vector, complete it to a lattice basis $v,w$, and subtract a multiple
of $v$ from $w$ so that
$|\langle v,w\rangle_Q|\le Q(v)/2$.  Since $Q(w)\ge Q(v)$ and
$\det(Q)=3/4$,
\[
 \tfrac34p^2=Q(v)Q(w)-\langle v,w\rangle_Q^2
 \ge\tfrac34Q(v)^2,
\]
which proves the claim.  A shortest vector has
$|a|+|b|=O(\sqrt p)$, in particular it is nonzero modulo $p^2$, so its
character is nontrivial and gives uniformly
\[
 \gamma(B)\le\left(\frac{2\pi^2}{3}+o(1)\right)p^{-3},
\]
using the Taylor expansion
$\frac{3-|1+e^{i\alpha}+e^{i\beta}|}{2}
=\frac{\alpha^2-\alpha\beta+\beta^2}{6}
+O((|\alpha|+|\beta|)^4)$.
For $p\equiv1\pmod3$, choose a root $t$ of
$t^2-t+1\equiv0\pmod p$.  Then $Q(a,b)$ is a positive multiple of
$p$ on $\Lambda_t\setminus\{0\}$, hence the preceding lattice bound
gives $\min Q=p$.  For centred exponent representatives with
$\max(|a|,|b|)\ge p^{2/3}$, the elementary cosine lower bound above
gives $\gamma\gg p^{-8/3}\gg p^{-3}$.
For the remaining representatives, Taylor's formula is uniform and
$Q(a,b)\ge p$, giving
$\gamma\ge(2\pi^2/3-o(1))p^{-3}$.
A shortest vector with $Q=p$ supplies the matching upper bound.  This
proves the claimed sharp leading constant along that subsequence.
\end{proof}

\begin{proposition}[A non-anchored eight-portrait design]
\label{prop:cfv7_nonanchored_eight}
Let $G=\operatorname{Dih}(\mathbb F_3^2)$, let $0<z_1<z_2$ be unknown
nodes and let $f_1,f_2:G\to(0,\infty)$ be unknown amplitudes, and put
$M_n(g)=z_1^nf_1(g)+z_2^nf_2(g)$ (a group-valued moment sequence, as in
the companion spectral-tomography article~\cite{MartinevskiSpectral}).
For $n=0,1,2,3$ observe the complete portraits of $M_n$ for the rotation
shift $c_n$ and for the reflection shift $c_ns$, where
\[
 c_0=(0,0),\quad c_1=(1,0),\quad c_2=(0,1),\quad c_3=(1,1).
\]
The resulting eight full portraits uniquely determine both nodes and
both amplitudes, up to their common ordering.  No fixed design with at
most seven full portraits and without supplementary scalar data can
recover every such parameter set.  The sufficiency part is specific to
$\mathbb F_3^2$; for general odd $H$ and $k$ nodes the dimension count
below gives at least $4k$ full portraits, and attainability is not
asserted.
\end{proposition}
\begin{proof}
Every complete portrait determines the total mass of the corresponding
group-valued moment.  Since every time $0,1,2,3$ is sampled, the four
total moments $m_n=w_1z_1^n+w_2z_2^n$ are known, with $w_j>0$.
The $2\times2$ Hankel matrix of $m_0,m_1,m_2$ is positive definite,
and elementary Prony reconstruction from $m_0,\ldots,m_3$ recovers the
two distinct nodes and their total weights.  The total mass of each coset
at the four times is also read off from the portraits, and the same
Vandermonde system gives the coset masses of $f_1$ and $f_2$.

It remains to reconstruct the amplitudes on each coset.  Fix a
nontrivial character of $\mathbb F_3^2$ indexed by
$u=(u_1,u_2)\ne0$.  Its phases at the four centres are
$\omega^{v_n}$, $\omega=e^{2\pi i/3}$, with
$(v_0,v_1,v_2,v_3)=(0,u_1,u_2,u_1+u_2)$ modulo $3$.
No phase appears three times, since that would force $u=0$.
Four values in three phase classes therefore contain a phase occurring
exactly twice; let its distinct time indices be $i,j$.  The two real
observations with that phase determine the two real coordinates of
the spectral Fourier amplitudes rotated by that phase, because
$\det\!\left(\begin{smallmatrix}z_1^i&z_2^i\\
 z_1^j&z_2^j\end{smallmatrix}\right)\ne0$ for distinct positive
$z_1,z_2$.  The other two phases differ from the repeated phase and
are therefore transverse to it in the real character plane of third
roots of unity.  After subtracting the known real contributions,
they determine the two imaginary coordinates through a second
invertible two-time Vandermonde system.  This proves injectivity on
both cosets and hence joint recovery of the full group-valued weights.

For the lower bound, restrict to amplitudes supported on either coset
with zero total mass at each node.  This is a real space of dimension
$2(|\mathbb F_3^2|-1)=16$, and with the nodes fixed the data depend
linearly on it.  A complete portrait whose shift is in
that coset contributes at most $(9-1)/2=4$ independent coordinates on
this subspace; shifts of the other coset contribute none.  Thus each
coset requires at least four portrait measurements, regardless of the
selected times.  Seven portraits cannot supply four to both cosets.
This lower bound already holds with known nodes and at strictly
positive base measures by small signed perturbations, completing the
proof.
\end{proof}

\begin{remark}[Scientific scope]\label{rem:cfv7_p12_scope}
The Fourier--Schur machinery, the $2\times2$ reduction over an Abelian
subgroup of index two (compare~\cite[Cor.~2.3]{AfshariMaghasedi}) and
the character-sum estimates are classical.  The generalized-dihedral
portrait criterion, its compatibility gap and its exact stability are
specialized consequences.  These results extend rather than supersede
the cyclic $D_{2m}$ theorems; the odd-order hypothesis on $H$ is
essential for the present statement.
\end{remark}


\section{Scope, companion interfaces and open problems}\label{sec:scope}
The article separates three notions that are often conflated.
\begin{enumerate}
\item A \emph{portrait} is a complete class distribution, equivalently a full vector of character expectations.
\item A \emph{scalar query} is one linear functional of the unknown law.
\item An \emph{empirical sample} is random data used to estimate one or more portraits.
\end{enumerate}
Theorems~\ref{thm:dihedral-exact}--\ref{cor:log-order} and Section~\ref{sec:cfv7_generalized_dih} concern deterministic inversion of exact or perturbed portrait vectors.  They do not provide statistical sample complexity.

The companion spectral-tomography article studies scalar Laplace queries, arbitrary positive spectra, finite-atom recovery and rational-grid precision~\cite{MartinevskiSpectral}.  Its exact observation quotient and cycle-rank results are useful comparisons, but a full portrait is not one Laplace query.  The real sharp constant used in Corollary~\ref{cor:binary} is proved in the companion profile article~\cite{MartinevskiProfile}.

Noise-semigroup asymptotics and Mellin, wrapped-Gaussian, Hilbert-Gaussian
and Jacobi examples concern distinct smoothing questions, not used in the
translated-portrait arguments. They are outside the scope of this article.

Natural remaining questions include:
\begin{itemize}
\item characterize the smallest faithful shift sets for general finite groups by the simultaneous matrix-spanning problem;
\item distinguish that problem from selecting the smallest family of irreducible representations for a structured law class;
\item optimize conditioning for weighted, adaptive or nonuniform dihedral designs with more than four portraits (all minimal four-portrait designs have the same conditioning, Theorem~\ref{thm:four-rigidity});
\item determine sharp matrix-valued dependence constants for three or more blocks;
\item develop statistical procedures for estimating complete portraits without confusing design size with sample size.
\end{itemize}

Two related mathematical questions are only partially resolved.  Full LCA characters and full compact matrix coefficients are faithful, but general weighted $L^p$ aggregation and minimal Schatten aggregation remain outside the present theorem.  The heavy-tail semigroup problem belongs to the reserved smoothing line.

\section*{Positioning of the contribution}
The full Fourier and Peter--Weyl foundations, finite-group character theory, Hoeffding concentration and simultaneous approximation are classical and are not claimed as new.  The matrix-spanning criterion is the direct trace-pairing form of finite Fourier inversion.  The contribution developed here is the translated-portrait architecture, the exact all-dihedral inversion and conditioning, and the explicit reduction of stable equally weighted portrait designs to the classical logarithmic design order. The matching logarithmic order is not claimed as an independent general theorem.  For generalized dihedral groups the mathematical content is the affine-generation criterion for portraits, the exact Gram spectrum, the sharp worst-case bound and the specialized $p^{-3}$ optimal-order stability estimate; the generation count itself is Bergman's quandle formula. The two-dimensional lattice principles and harmonic-frame background have prior literature (see, e.g.,~\cite{BoettcherFiniteGroupLattices}), and priority of the specialized optimal-order application remains unresolved. The new results are stated with their precise hypotheses and with classical analytic antecedents distinguished from the specialized portrait conclusions.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}